\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\allowdisplaybreaks[2]
\title{The dimension exponent for snowflakes\\of normed spaces in \(L_p\)}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For \(0<\omega<1\) and \(2<p<\infty\), we determine the least exponent
\(\beta\) for which the \(\omega\)-snowflake of every \(k\)-dimensional
normed space embeds into \(L_p\) with distortion \(O(k^\beta)\). The
answer is \(\omega/2\), resolving Question~48 of Naor's \emph{An average
John theorem}. Our examples are norms defined by polynomially many
linear functionals. They require distortion at least a constant times
\((k/\log(2k))^{\omega/2}\). A finite set of sign vectors supplies both the
norm and the directions in which we test the derivative of a smoothed
embedding. We also give a proof on a finite integer grid.
\end{abstract}

\section{The question and the result}

We use the real space \(L_p=L_p([0,1],dt;\R)\). For a real normed space
\(X\) and \(0<\omega<1\), an embedding of its \(\omega\)-snowflake
with distortion at most \(D\) is a map \(f:X\to L_p\) that, after
rescaling, satisfies
\begin{equation}\label{eq:distortion}
  \|x-y\|_X^\omega\le \|f(x)-f(y)\|_p
   \le D\|x-y\|_X^\omega\qquad(x,y\in X).
\end{equation}
Write \(b(\omega,p)\) for the infimum of the exponents \(\beta\in(0,1]\)
for which some \(A=A(\omega,p,\beta)<\infty\) allows
\(D\le A k^\beta\) simultaneously for all \(k\ge1\) and all real
\(k\)-dimensional \(X\), with the map chosen separately for each \(X\).
Naor \cite[Lemma~2 and Question~48]{naor} obtained the sharp power
\(\omega/2\) for Hilbert space, noted the corresponding conclusion
for \(1\le p\le2\), and asked for \(b(\omega,p)\) when \(p>2\).
Here the distortion controls every pair in the source.

\begin{theorem}\label{thm:main}
Fix \(0<\omega<1\) and \(2<p<\infty\). There exist positive constants
\(c,C\) depending only on \(p,\omega\) such that for all integers \(k\ge1\)
the following hold.
\begin{enumerate}
\item Every real \(k\)-dimensional normed space admits a map as in
\eqref{eq:distortion} with \(D\le C k^{\omega/2}\).
\item Some real \(k\)-dimensional normed space \(X_k\) satisfies
\[
 D\ \ge\ c\left(\frac{k}{\log(2k)}\right)^{\omega/2}
\]
for every map as in \eqref{eq:distortion}. This estimate already holds
on a suitable finite subset of \(X_k\).
\end{enumerate}
Consequently \(b(\omega,p)=\omega/2\), and the infimum is attained.
\end{theorem}

The main point is the choice of \(X_k\). Each selected direction \(u\)
will have norm \(k\), while a typical Gaussian displacement will have
norm at most of order \(\sqrt{k\log(2k)}\). Yet against \emph{any} scalar
gradient the directional derivatives have a bounded \(p\)-th moment
relative to the Euclidean length of that gradient. Matching a high
even moment of independent signs lets us arrange all three properties
with the same directions. We use smoothing and Bessel's inequality to
control the gradient, and translation averaging to compare its bound
with the long increments. A discrete version of this argument makes
the finite obstruction explicit.

\section{Signs and a small set of directions}

We write \(|z|_2\) for the Euclidean norm. The notation
\(\langle u,z\rangle\) denotes the usual real inner product.
All logarithms are natural.

\begin{lemma}\label{lem:signs}
For every \(q>0\) there are constants \(c_q,C_q>0\) such that for a vector
\(\varepsilon\) of independent uniform signs and any \(z\in\R^d\),
\[
 c_q |z|_2\le
 \big(\E|\langle\varepsilon,z\rangle|^q\big)^{1/q}
 \le C_q |z|_2.
\]
For even positive integers \(q\) one can take \(C_q=\sqrt q\).
\end{lemma}

\begin{proof}
Set \(S=\langle\varepsilon,z\rangle\). For \(q=2r\), only products
in which each index occurs an even number of times contribute to
\(\E S^{2r}\). Each such product is nonnegative and admits at least one
pairing of its \(2r\) positions with equal indices in every pair.
Summing over all pairings, with independent index choices for each
pair, gives
\[
 \E S^{2r}\le (2r-1)!!\,|z|_2^{2r}\le(2r)^r|z|_2^{2r}.
\]
Monotonicity of probability moments gives the remaining upper bounds.
For the lower bound suppose \(|z|_2=1\) by homogeneity, the zero case being
immediate. Then \(\E S^2=1\), \(\E S^4\le3\), and Cauchy--Schwarz gives
\(1\le 1/2+\sqrt{3\,\mathbb P(|S|\ge1/\sqrt2)}\).
Thus \(c_q=2^{-1/2}12^{-1/q}\) suffices.
\end{proof}

\begin{lemma}\label{lem:directions}
Let \(m\) be the least even integer at least \(p\). There is a set
\(U\subseteq\{-1,1\}^k\) of size \(M\le k^m+1\) with positive
weights \(a_u\) summing to one such that for all \(z\in\R^k\),
\[
 \sum_{u\in U} a_u \langle u,z\rangle^2=|z|_2^2,\qquad
 \left(\sum_{u\in U} a_u |\langle u,z\rangle|^p\right)^{1/p}
 \le\sqrt m\,|z|_2 .
\]
\end{lemma}

\begin{proof}
Take the expectation of \(\varepsilon^{\otimes m}\) for \(k\)
independent uniform signs. This is a convex combination of tensors in
\(\R^{k^m}\), so it is a combination of at most \(k^m+1\) of them.
Indeed, if more points occur with positive weights, take a nonzero
affine dependence and subtract a multiple from the weights until some
weight first vanishes. This preserves both the sum of the weights and
their barycentre. Iteration gives the desired support \(U\).
The resulting weights preserve every second moment
\(\E\varepsilon_i\varepsilon_j\), since the product is unchanged by
multiplication by \(\varepsilon_1^{m-2}\). They also preserve the
\(m\)-th moment of each linear form. Apply Lemma~\ref{lem:signs}
and monotonicity of probability moments.
\end{proof}

\section{An embedding at the upper exponent}
\label{sec:upper}

\begin{proposition}\label{prop:upper}
Fix $0<\omega<1$ and $2<p<\infty$. There exists $B_{\omega,p}<\infty$
such that for every real normed space $X$ of dimension $k\ge1$ there is
a map $f:X\to L_p([0,1])$ satisfying, for all $x,y\in X$,
\[
 \|x-y\|_X^\omega\le\|f(x)-f(y)\|_p
 \le B_{\omega,p} k^{\omega/2}\|x-y\|_X^\omega .
\]
\end{proposition}

\begin{proof}
We give the construction to make explicit both the dimension dependence
and the realization in real $L_p([0,1])$.

\paragraph{A Euclidean comparison.}
Identify $X$ linearly with $\R^k$ and represent the dual unit ball
$K$ by column vectors $z$ acting as $x\mapsto z^\top x$.
Choose a matrix $A$ maximizing the determinant in
$\mathcal C=\operatorname{conv}\{zz^\top:z\in K\}$.
Indeed, $K$ is compact and $\mathcal C$ is compact as well. To see the
latter, in any combination with more than $k^2+1$ positive coefficients
the matrices are affinely dependent. Vary the coefficients along this
dependence until one first vanishes, preserving the sum and the
represented matrix. Iteration realizes $\mathcal C$ as the continuous
image of the product of $K^{k^2+1}$ and the closed probability simplex
on $k^2+1$ points.
Every matrix in $\mathcal C$ is positive semidefinite. By averaging the
outer products of sufficiently small positive multiples of the coordinate
vectors we obtain a positive multiple of the identity. Thus $\det A>0$.

For $z\in K$ and $t>0$ the matrix $(A+tzz^\top)/(1+t)$ belongs to
$\mathcal C$. Maximality gives
\[
 1+t z^\top A^{-1} z
 =\frac{\det(A+tzz^\top)}{\det A}
 \le (1+t)^k .
\]
For the equality, factor out $A$ and expand
$\det(I+t(A^{-1}z)z^\top)$ by multilinearity in the columns. All
terms choosing two or more columns from the perturbation vanish.
Taking $t=1/k$ gives $z^\top A^{-1}z\le(e-1)k\le 2k$.
By Cauchy--Schwarz for the inner product induced by $A$,
\[
 |z^\top x|^2 \le (z^\top A^{-1}z)(x^\top A x) \le 2k\,x^\top A x.
\]
Taking the supremum over $z\in K$ and using Hahn--Banach gives the
lower estimate below. For the upper estimate, write
$A=\sum_{i=1}^n w_i z_i z_i^\top$ with $z_i\in K$, $w_i\ge0$ and
$\sum_i w_i=1$. The linear map
$T x=(\sqrt{w_i}\,z_i^\top x)_{i=1}^n$ satisfies
\begin{equation}\label{eq:upper-euclidean}
 (2k)^{-1}\|x\|_X^2\le |T x|_2^2=x^\top A x\le \|x\|_X^2 .
\end{equation}

\paragraph{The scalar snowflake.}
Put $q=\omega p$. For $s\in\R$ and $j\in\mathbb Z$ set
\[
 \Phi_j(s)=2^{j\omega}\big(\cos(2^{-j}s)-1,\ \sin(2^{-j}s)\big).
\]
We claim that $\Phi=(\Phi_j)_{j\in\mathbb Z}$ takes values in
$\ell_p(\mathbb Z\times\{1,2\})$ and satisfies
\begin{equation}\label{eq:upper-scalar}
 a |s-t|^\omega\le\|\Phi(s)-\Phi(t)\|_{\ell_p}
 \le b |s-t|^\omega
\end{equation}
with $a=2^{-\omega}\sqrt{2}\sin(1/2)>0$ and
\[
 b^p=\frac{2^p}{1-2^{-q}}+\frac{1}{1-2^{-p(1-\omega)}} .
\]
For $d=|s-t|>0$ choose $m\in\mathbb Z$ with $2^m\le d<2^{m+1}$.
The Euclidean length of the $j$-th difference is
$2^{1+j\omega}|\sin(2^{-j-1}d)|$, so its $\ell_p^2$ norm is at most
$2^{j\omega}\min\{2,2^{-j}d\}$. Summing the $p$-th powers over $j\le m$
gives at most $2^p d^q/(1-2^{-q})$. For $j\ge m+1$ the sum is at most
$d^p 2^{-(m+1)p(1-\omega)}/(1-2^{-p(1-\omega)})$.
Since $d<2^{m+1}$ this proves the upper estimate, and taking $t=0$
proves membership. At $j=m$ the sine argument lies in $[1/2,1)$, and
one of the two coordinates has absolute value at least the Euclidean
length divided by $\sqrt{2}$. This gives the lower estimate. For
$d=0$ both estimates hold trivially.

\paragraph{Combining the coordinates.}
Let $\Sigma=\{-1,1\}^n$ with the uniform probability measure. For
$\varepsilon\in\Sigma$ define the $\varepsilon$-block of $F(x)$ by
\[
 F(x)_\varepsilon=|\Sigma|^{-1/p}\Phi(\langle\varepsilon,T x\rangle).
\]
Thus $F$ takes values in $\ell_p(\Sigma\times\mathbb Z\times\{1,2\})$.
By \eqref{eq:upper-scalar} its $p$-th power distance is bounded below
and above by $a^p$ and $b^p$, respectively, times
$\E_\varepsilon|\langle\varepsilon,T(x-y)\rangle|^q$.
By Lemma~\ref{lem:signs} and \eqref{eq:upper-euclidean} this yields
\[
 a c_q^\omega (2k)^{-\omega/2}\|x-y\|_X^\omega
 \le\|F(x)-F(y)\|_{\ell_p}
 \le b C_q^\omega\|x-y\|_X^\omega .
\]

Enumerate the coordinates by $r=1,2,\ldots$ and send a sequence
$(v_r)$ to the function taking value $2^{r/p}v_r$ on
$(2^{-r},2^{1-r}]$ and value zero at the origin. This is a real linear
isometry into $L_p([0,1])$ by summation over disjoint intervals.
Apply this isometry to $(2k)^{\omega/2}F/(a c_q^\omega)$ to obtain
$f$, with $B_{\omega,p}=2^{\omega/2}(b/a)(C_q/c_q)^\omega$.
\end{proof}

\section{The lower bound by Gaussian smoothing}
\label{sec:lower-gaussian}

\begin{proposition}\label{prop:lower-gaussian}
Fix $2<p<\infty$ and $0<\omega<1$. For each integer $k\ge1$ there is a
norm $\|\cdot\|_X$ on $\mathbb R^k$ such that every map
$f:\mathbb R^k\to L_p([0,1])$ satisfying
\begin{equation}\label{eq:gauss-dist}
 \|x-y\|_X^\omega\le \|f(x)-f(y)\|_p
       \le D\|x-y\|_X^\omega \qquad(x,y\in\mathbb R^k)
\end{equation}
obeys
\[
 D\ge c_{p,\omega}\left(\frac{k}{\log(2k)}\right)^{\omega/2},
\]
where $c_{p,\omega}>0$ is independent of $k$ and $f$.
\end{proposition}

\begin{proof}
We will choose directions that are long in $X$ but have bounded
average $p$-th moments against every Euclidean unit vector. A standard
Gaussian displacement will be short in $X$. Smoothing at this scale
allows us to test all the directions against a single gradient at
each point.

\paragraph{The norm and the smoothing scale.}
Take $U$, $M=|U|$, and the probability weights $(a_u)_{u\in U}$
from Lemma~\ref{lem:directions}. Thus $U\subseteq\{-1,1\}^k$,
$M\le k^m+1$ for the least even integer $m\ge p$, and for every
$z\in\mathbb R^k$ we have
\begin{equation}\label{eq:gauss-design}
 \sum_{u\in U} a_u\langle u,z\rangle^2=|z|_2^2,\qquad
 \sum_{u\in U} a_u|\langle u,z\rangle|^p\le m^{p/2}|z|_2^p.
\end{equation}
Set $\|x\|_X=\max_{u\in U}|\langle u,x\rangle|$.
By \eqref{eq:gauss-design} this is a norm. Cauchy--Schwarz gives
$\|x\|_X\le \sqrt{k}|x|_2$, and testing $u$ against itself gives
$\|u\|_X=k$ for every $u\in U$.
For a standard Gaussian $G$ in $\mathbb R^k$, each
$k^{-1/2}\langle u,G\rangle$ is standard normal. Thus
\[
 \mathbb P(\|G\|_X>\sqrt{k}t)\le 2M e^{-t^2/2}\qquad(t\ge0).
\]
With $a=\sqrt{2\log(2M)}$, this bounds
$\mathbb P(k^{-1/2}\|G\|_X>a+s)$ by $e^{-s^2/2}$ for $s\ge0$.
Integrating this tail bounds every fixed positive moment of
$(k^{-1/2}\|G\|_X-a)_+$ independently of $k$.
Since $M\le k^m+1$, it follows that
\begin{equation}\label{eq:gauss-scale}
 S:=\big(\mathbb E\|G\|_X^{\omega p}\big)^{1/p}
       \le C_{p,\omega}(k\log(2k))^{\omega/2}.
\end{equation}

\paragraph{A gradient estimate.}
Define $h(x)=\mathbb E f(x+G)$ by Bochner integration. By
\eqref{eq:gauss-dist}, $f$ is continuous and grows at most as
$\|f(0)\|_p+D k^{\omega/2}|x|_2^\omega$ in norm. Hence $h$ is continuously
differentiable and
\[
 \partial_i h(x)=\mathbb E\big[G_i F_x(G)\big],
 \qquad F_x(G)=f(x+G)-f(x).
\]
Indeed, differentiate the Gaussian density in the integral with
variable $y=x+G$ and use $\mathbb E G_i=0$. Locally in $x$ the
density and its first derivatives are dominated by a constant times
$(1+|y|_2)e^{-|y|_2^2/4}$, justifying differentiation.
Also,
\begin{equation}\label{eq:gauss-residual}
 \|h(x)-f(x)\|_p^p\le\mathbb E\|F_x(G)\|_p^p\le D^p S^p .
\end{equation}

For fixed $x$, identify $F_x$ with its scalar representative on the
product of Gaussian space and $[0,1]$ by Fubini's theorem. Then
$b_x(t)=(\partial_i h(x)(t))_{i=1}^k$ is given almost everywhere by
the corresponding scalar integrals. Since $p>2$, the section
$F_x(\cdot,t)$ lies in Gaussian $L_2$ for almost every $t$.
Bessel's inequality for the orthonormal family $G_1,\ldots,G_k$
and Jensen's inequality give
\[
 |b_x(t)|_2^p
 \le \big(\mathbb E |F_x(G,t)|^2\big)^{p/2}
 \le \mathbb E |F_x(G,t)|^p.
\]
Apply \eqref{eq:gauss-design} to $b_x(t)$, integrate in $t$, and
use \eqref{eq:gauss-residual} to obtain the uniform estimate
\begin{equation}\label{eq:gauss-gradient}
 \sum_{u\in U}a_u\|Dh(x)[u]\|_p^p
 \le m^{p/2}\int_0^1 |b_x(t)|_2^p\,dt
 \le m^{p/2} D^p S^p .
\end{equation}

\paragraph{Translation averaging.}
Let $Q_R=[-R,R]^k$ for $R>0$. By the fundamental theorem of calculus
and Jensen's inequality,
\[
 \|h(x+u)-h(x)\|_p^p
 \le \int_0^1\|Dh(x+s u)[u]\|_p^p\,ds .
\]
For every $s\in[0,1]$ and $u\in U$, the translated box $Q_R+s u$ lies
in $Q_{R+1}$. Translating the integral separately for each $u$ and
$s$, then enlarging to this common box before summing, yields
\[
 \frac{1}{|Q_R|}\int_{Q_R}\sum_{u\in U}a_u
       \|h(x+u)-h(x)\|_p^p\,dx
 \le (1+1/R)^k m^{p/2} D^p S^p
\]
by \eqref{eq:gauss-gradient}. On the other hand,
\eqref{eq:gauss-dist} and \eqref{eq:gauss-residual} imply for every
$x,u$ that
\[
 k^\omega\le 2DS+\|h(x+u)-h(x)\|_p .
\]
Averaging and using the preceding moment estimate gives
$k^\omega\le (2+(1+1/R)^{k/p}\sqrt m)DS$.
Let $R$ tend to infinity for fixed $k$ and invoke
\eqref{eq:gauss-scale} to conclude.
\end{proof}

\section{A finite-difference proof of the lower bound}
\label{sec:discrete}

This proof uses only finite averages on the source. In particular, it suffices
to impose the distortion inequalities on the integer lattice. The key
identity expresses a unit shift of a smoothed function by fixing one sign
in each row of a random sign matrix. Averaging the location of the fixed
sign isolates an orthogonal family in the linear part of the identity.

\begin{lemma}\label{lem:finite-shifts}
Let $I$ be finite, $v_i\in\mathbb Z^k$ and
$g_i:\mathbb Z^k\to\R$ bounded for each $i\in I$. If for every
$x\in\mathbb Z^k$ one has
\[
 c\le \sum_{i\in I}\big(g_i(x+v_i)-g_i(x)\big),
\]
then $c\le0$.
\end{lemma}
\begin{proof}
Induct on $|I|$, the empty case being immediate. Fix $i\in I$ and
a positive integer $L$. Sum the hypothesis at $x+\ell v_i$ for
$0\le\ell<L$. The $i$-th contribution telescopes to
$g_i(x+Lv_i)-g_i(x)\le2\sup_y|g_i(y)|$. The remaining contributions
are differences of the bounded functions
$\widetilde g_j(x)=\sum_{\ell=0}^{L-1}g_j(x+\ell v_i)$
in the directions $v_j$, since translations commute. The induction
hypothesis gives $Lc-2\sup_y|g_i(y)|\le0$. As $L$ is arbitrary,
$c\le0$.
\end{proof}

\begin{proposition}\label{prop:discrete}
Let $k\ge1$, $2<p<\infty$ and $0<\omega<1$. Let $m$ be the least
even integer at least $p$. Take the sign vectors $u\in U$, weights
$a_u$ and $M=|U|\le k^m+1$ of Lemma~\ref{lem:directions}, and define
$\|x\|_X=\max_{u\in U}|\langle u,x\rangle|$. Suppose that
$f:\mathbb Z^k\to L_p([0,1])$ satisfies
\[
 \|x-y\|_X^\omega\le\|f(x)-f(y)\|_p
 \le D\|x-y\|_X^\omega\qquad (x,y\in\mathbb Z^k).
\]
Then for every even integer $r\ge\max\{2,\omega p\}$,
\begin{equation}\label{eq:discrete-bound}
 D\ge \frac{2^\omega}{4+2\sqrt m}
        \left(\frac{\sqrt k}{\sqrt r\, M^{1/r}}\right)^\omega.
\end{equation}
In particular $D\ge c_{p,\omega}(k/\log(2k))^{\omega/2}$.
\end{proposition}

\begin{proof}
Set $N=2^k$ and $n=N^2$. Let $(\varepsilon_{ij})_{1\le i\le k,\,1\le j\le n}$
be independent uniform signs. Write $Y^{(s)}_i=\sum_{j=1}^s\varepsilon_{ij}$
for $0\le s\le n$, and set $Y=Y^{(n)}$. By the even moment bound in
Lemma~\ref{lem:signs},
\[
 \E\|Y^{(s)}\|_X^r
 \le \sum_{u\in U}\E|\langle u,Y^{(s)}\rangle|^r
 \le M(rks)^{r/2}.
\]
Thus for all $x\in\mathbb Z^k$ and $s\le n$, monotonicity of probability
moments gives
\begin{equation}\label{eq:discrete-noise}
 \left(\E\|f(x+Y^{(s)})-f(x)\|_p^p\right)^{1/p}
 \le D\left(\E\|Y^{(s)}\|_X^r\right)^{\omega/r}
 \le \Delta,\qquad
 \Delta:=D\big(N\sqrt{rk}\,M^{1/r}\big)^\omega.
\end{equation}
In particular $F(x):=\E f(x+Y^{(n-1)})$ satisfies
$\|F(x)-f(x)\|_p\le\Delta$.

\paragraph{A shift identity.}
Put $R_i=Y_i/N$. These variables are independent and centered with
$\E R_i^2=1$. For $b\in\{-1,1\}^k$, let
\[
 P_b=\prod_{i=1}^k(1+b_iR_i/N).
\]
We have the exact identity
\begin{equation}\label{eq:discrete-shift}
 F(x+b)=\E\big[P_b f(x+Y)\big].
\end{equation}
Indeed, fix one column $j_i$ in each row $i$. Multiplying the uniform
probability mass by $\prod_i (1+b_i\varepsilon_{i j_i})$ fixes
$\varepsilon_{i j_i}=b_i$ and leaves all other entries independent
uniform signs. Under this law $Y$ has the distribution of $b+Y^{(n-1)}$.
Averaging over the $n^k$ choices of $(j_i)_i$ replaces the multiplier
by $P_b$ because $Y_i/n=R_i/N$.

Write $P_b=1+N^{-1}\sum_i b_i R_i+Q_b$. A term of degree $d$ in the
expansion of $P_b$ has probability $L_2$ norm $N^{-d}$ by independence.
There are at most $2^k=N$ terms of degree at least two, whence
\begin{equation}\label{eq:discrete-remainder}
 \big(\E |Q_b|^2\big)^{1/2}\le N\cdot N^{-2}=N^{-1}.
\end{equation}

\paragraph{The first-order term.}
At a fixed $x$, put $H=f(x+Y)-f(x)$ and $B_i=\E[R_i H]$.
Choose measurable representatives for the finitely many values of $H$,
so $B_i(t)=\E[R_i H(t)]$ almost everywhere. Orthogonality of the $R_i$
and Jensen's inequality give
\[
 \left(\sum_i |B_i(t)|^2\right)^{p/2}
 \le \big(\E |H(t)|^2\big)^{p/2}\le \E |H(t)|^p.
\]
Apply the direction moment bound of Lemma~\ref{lem:directions} to
$(B_i(t))_i$ and integrate in $t$. By \eqref{eq:discrete-noise},
\[
 \sum_{u\in U}a_u\left\|\sum_i u_i B_i\right\|_p^p
 \le m^{p/2}\E\|H\|_p^p\le m^{p/2}\Delta^p.
\]
Also, by Cauchy--Schwarz and \eqref{eq:discrete-remainder},
\[
 \|\E[Q_b H]\|_p
 \le(\E |Q_b|^2)^{1/2}(\E\|H\|_p^2)^{1/2}\le\Delta/N.
\]
Since $\E P_b=1$, subtracting the two identities
\eqref{eq:discrete-shift} with $b=u,-u$ gives
\[
 F(x+u)-F(x-u)=\frac2N\sum_i u_i B_i+\E[(Q_u-Q_{-u})H].
\]
Consequently $d_u(x):=\|F(x+u)-F(x-u)\|_p$ satisfies
\begin{equation}\label{eq:discrete-local}
 \sum_{u\in U}a_u d_u(x)\le (2\sqrt m+2)\Delta/N
\end{equation}
by the triangle inequality and the probability moment bound above.

\paragraph{Long segments.}
We have $\|u\|_X=k$ by testing $u$ against itself. For $0\le j<N$ set
$v_{uj}=(2j+1-N)u$. Joining $x-Nu$ to $x+Nu$ in $N$ steps gives
\[
 (2Nk)^\omega\le 2\Delta+\sum_{j=0}^{N-1}d_u(x+v_{uj}).
\]
Average over $u$ and subtract $N\sum_u a_ud_u(x)$, using
\eqref{eq:discrete-local}. The result is
\[
 (2Nk)^\omega-(4+2\sqrt m)\Delta
 \le\sum_{u\in U}\sum_{j=0}^{N-1}a_u\big(d_u(x+v_{uj})-d_u(x)\big).
\]
The functions $d_u$ are bounded by $D(2k)^\omega$ since $F$ is an
average of translates of $f$. Lemma~\ref{lem:finite-shifts} makes the
left-hand side nonpositive, which proves \eqref{eq:discrete-bound}.
Taking the least even $r\ge\max\{2,\omega p,\log M\}$ gives $M^{1/r}\le e$
and $r\le C_p\log(2k)$, as required.
\end{proof}

\begin{remark}[A finite grid]\label{rem:grid}
The same power and logarithm hold on an explicit finite set.
Let \(B,B^+\) be the integer cubes centered at zero of radii \(kN\)
and \((k+1)N\) in the maximum norm, respectively, and let \(S_k\)
be the integer cube of radius \((k+1)N+n\). Suppose the distortion
inequalities hold only on \(S_k\). The estimates through
\eqref{eq:discrete-local} hold for \(x\in B^+\), since the noise and the
shifted noise have coordinates of absolute value at most \(n\).
For \(x\in B\), the long segment and all its translated centers lie
in \(B^+\). Average its estimate over \(x\in B\) and \(u\in U\).
For each \(u,j\), translation sends \(B\) injectively into \(B^+\),
so nonnegativity gives
\[
 (2Nk)^\omega
 \le 2\Delta+\frac{N}{|B|}\sum_{y\in B^+}\sum_{u\in U}a_u d_u(y)
 \le \big(2+e(2\sqrt m+2)\big)\Delta .
\]
Here \(|B^+|/|B|\le(1+1/k)^k\le e\). With the same choice of \(r\)
this proves the claimed finite obstruction.
\end{remark}

\section{The exponent}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:upper} gives the upper bound.
Proposition~\ref{prop:lower-gaussian} gives the lower bound on the
whole space, and Remark~\ref{rem:grid} gives the same order
on a finite subset. If \(\beta<\omega/2\), then
\[
 \frac{k^{\omega/2-\beta}}{(\log(2k))^{\omega/2}}\longrightarrow\infty
 \qquad(k\longrightarrow\infty).
\]
Thus no fixed constant can work for such a \(\beta\). Every
\(\beta\in[\omega/2,1]\) works by the upper bound and \(k\ge1\).
\end{proof}

The lower bound leaves open whether the logarithmic factor can be
removed in the worst-case distortion.

\paragraph{Scope of the formalization.}
The accompanying Lean project addresses the exponent statement for
real normed spaces, including admissibility at \(\omega/2\) and the
exclusion of every smaller positive exponent. Its lower bound uses the
finite-difference argument with a moment order chosen for each strict
gap in exponents. The Gaussian proof, the quantitative logarithmic
estimate and the explicit finite cube are additional results of the
paper, outside the scope of the formalization.

\paragraph{Disclosure.}
Siyuan Li set the research goals and acceptance criteria. OpenAI's
Codex, using GPT models, developed the arguments, drafted the text,
wrote the Lean code and performed internal checks. No independent
human peer review is claimed.

\end{document}